\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[width=160mm,height=242mm,headheight=14pt,headsep=14pt,footskip=26pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{newtxtext,newtxmath}

\usepackage{microtype,booktabs,enumitem,needspace,fancyhdr,xcolor}
\usepackage[unicode,bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=0]{hyperref}
\usepackage{bookmark}
\definecolor{navy}{HTML}{183855}
\hypersetup{colorlinks=true,linkcolor=navy,urlcolor=navy,citecolor=navy,
  pdftitle={Independence of Erd\H{o}s Problem 1167 from ZFC},
  pdfauthor={Brian Yu},pdfsubject={Set theory and partition relations},
  pdfkeywords={Erd\H{o}s Problem 1167, negative stepping up, partition calculus, singular cardinals, forcing, Lean}}
\setlist{topsep=4pt plus 1pt,partopsep=0pt,itemsep=2pt,parsep=1pt,leftmargin=1.6em}
\newcommand{\pp}[1]{\par\Needspace{3.8\baselineskip}\smallskip\noindent\textit{#1.}\enspace}
\newcommand{\stated}[1]{\par\Needspace{5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\proofend}{\unskip\nobreak\hfill\ensuremath{\square}}
\newcommand{\mf}[1]{{\small\texttt{#1}}}
\newcommand{\sect}[1]{\S\ref{p:#1}}
\newcommand{\sects}[2]{\S\S\ref{p:#1}--\ref{p:#2}}
\newcommand{\prooflink}[2]{\href{https://github.com/spiderduckpig/erdos-1167-lean/blob/8b48ac697a0c833dfc2208822f7a26a68001286f/#1}{#2}}
\newcommand{\leandoc}[1]{\prooflink{Step1167/#1.lean}{\mf{#1}}}
\newcommand{\cf}{\operatorname{cf}}
\newcommand{\ot}{\operatorname{otp}}
\newcommand{\Ad}{\operatorname{Add}}

\newcommand{\ra}{\longrightarrow}
\newcommand{\nra}{\nrightarrow}
\newcommand{\AP}{\Phi}
\newcommand{\LL}{\mathbf L}
\newcommand{\HC}{\mathbb H}
\newcommand{\nP}{\mathsf{P}}
\newcommand{\nT}{\mathsf{T}}
\newcommand{\ZFC}{\mathsf{ZFC}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Independence of Erd\H{o}s Problem 1167 from ZFC\par}
\vspace{9pt}
{\large\scshape Brian Yu\par}
\end{center}
\begin{abstract}
\noindent
Erd\H{o}s, Hajnal and Rado asked whether failure of a partition relation on
$r$-element subsets of an infinite cardinal $\lambda$ implies failure on
$(r+1)$-element subsets of $2^\lambda$ when each target is increased by cardinal
addition of one. For finite $r\ge 2$, at least two colors and cardinal targets
greater than $r$, we prove that this cardinal formulation of Erd\H{o}s Problem
1167 is independent of ZFC if ZFC is consistent. It holds in the
constructible universe. In a forcing extension, with $\chi=\aleph_{\omega_2}$,
there is a pair coloring of $\chi$ with no blue set of size $\chi$ and no
monochromatic triangle in any of countably many other colors. Yet every triple
coloring of $2^\chi$ in the same colors has a blue set of size $\chi$ or a
monochromatic four-element set in another color. Both models can satisfy the
continuum hypothesis, $2^{\aleph_1}=\aleph_2$ and this positive triple relation.
We formalize the independence and equiconsistency results in Lean.
\end{abstract}

\section{The question and the two models}\label{intro}

For a set $X$ let $[X]^r$ denote its family of $r$-element subsets.
Write $\tau\ra(\kappa_j:j\in J)^r$ if every coloring of $[X]^r$ by $J$,
where $|X|=\tau$, admits some $j\in J$ and $Y\subseteq X$ of
cardinality $\kappa_j$ with $[Y]^r$ entirely of color $j$.
Write $\tau\nra(\cdots)^r$ for failure. A coloring witnessing failure
will be called a countercoloring.

The negative stepping-up question of Erd\H{o}s, Hajnal and Rado
\cite[Problem 2, p.~20]{EH} asks whether the existence of a countercoloring
at one arity implies its existence at the next. In contrapositive form
the implication is
\begin{equation}\label{step}
  2^\lambda\ra(\kappa_j+1:j\in J)^{r+1}
  \quad\Longrightarrow\quad
  \lambda\ra(\kappa_j:j\in J)^r .
  \tag{SU}
\end{equation}
Let $\AP$ denote the universal closure of \eqref{step} for
$\lambda$ an infinite cardinal, $2\le r<\omega$, at least two colors,
and cardinals $\kappa_j>r$. Addition is cardinal addition. In particular
$\kappa_j+1=\kappa_j$ whenever $\kappa_j$ is infinite. These are the
parameters of the cardinal formulation of
\href{https://www.erdosproblems.com/1167}{Erd\H{o}s Problem 1167}
in \cite{FC}. One can index $J$ by an ordinal by relabeling the colors.

\stated{Theorem A} Relative to the consistency of ZFC there is a model
of ZFC in which, for $\chi=\aleph_{\omega_2}$,
\[
 \begin{aligned}
     2^\chi&\ra(\chi,(4)_{n<\omega})^3,\\
     \chi&\nra(\chi,(3)_{n<\omega})^2.
 \end{aligned}                                                    \tag{1}
\]
We have one distinguished color, blue, with target $\chi$, and countably
many secondary colors, each with target four above and three below.
Thus (1) refutes \eqref{step} at $r=2$. We can arrange
$2^{\aleph_0}=\aleph_1$ and $2^{\aleph_1}=\aleph_2$.

\stated{Theorem B} In the constructible universe $\LL$, $\AP$ holds.
GCH and Jensen's $\square_\mu$ for all singular $\mu$ of
uncountable cofinality suffice. For (1), both positive arrows
hold under CH if $\chi$ is a strong limit.

Write $\nT$ and $\nP$ for the positive triple and pair relations
at the fixed parameters. The relation $\nT$ quantifies over the
triples of a set of size $2^\chi$ as computed in the model in question.

\stated{Theorem C} If ZFC is consistent, the three sentences $\AP$, $\nT\Rightarrow\nP$
and $\nP$ are each independent of
\[
 \ZFC+\big(2^{\aleph_0}=\aleph_1\big)+\big(2^{\aleph_1}=\aleph_2\big)+\nT .
\]
In particular $\ZFC+\AP$ and $\ZFC+\neg\AP$ are each equiconsistent with ZFC.

\begin{center}
\small
\begin{tabular}{@{}lccc@{}}
\toprule
Model & Triple relation $\nT$ & Pair relation $\nP$ & Full assertion $\AP$\\
\midrule
Constructible ground & True & True & True\\
Product extension & True & False & False\\
\bottomrule
\end{tabular}
\end{center}
The obstruction uses infinitely many colors. Our argument leaves
open whether GCH alone proves $\AP$ or ZFC proves the two-color case.

\subsection{Why the two arrows can separate}
A familiar way to handle triples is to find an increasing sequence
on which the first two points determine the color of a triple.
Here a sequence of length $\chi+1$ would leave a pair coloring
on precisely the cardinal where the required pair relation fails.
We use two lengths instead. Put $\theta=\operatorname{cf}\chi=\aleph_2$.
We first choose one representative from each of $\theta$ blocks and
keep a common last point. A triangle in a secondary color for the
induced pair coloring would give a four-set of that color by adjoining
the last point. At $\theta$ we can therefore find $\theta$ representatives
all of whose pairs are blue.

We next replace those representatives by sets of sizes cofinal in $\chi$.
For the argument to work we must plan for these replacements before
choosing the representatives. Triples meeting more than one block
pose three different requirements.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Block indices & Information preserved when enlarging blocks\\
\midrule
$i<j<k$ & A decision with the common last point\\
$i,i,j$ with $i<j$ & A decision using the later representative as endpoint\\
$i,j,j$ with $i<j$ & A test valid for all permitted copies of the earlier vertex\\
\bottomrule
\end{tabular}
\end{center}
The last row explains a feature of the proof. We test whether a secondary
color is \emph{possible} as the coordinates specific to the earlier point
vary. A negative answer protects every permitted copy. If several earlier
points yield positive answers, we can realize them together because
their respective sets of private coordinates are disjoint.

The opposite requirement, that no blue set of size $\chi$ exist for
one particular pair coloring, uses separate generic binary rows. A ladder
guesses intervals far enough along these rows to force a secondary
edge inside any proposed blue set. A local thinning of the ladders
prevents secondary triangles.

\subsection{Precedents and scope}
Both lower bounds matter \cite{FC}. Take $r=2$ and $\lambda=\aleph_0$.
With one color and target $\aleph_1$ \cite{Zeraoulia}, the upper arrow
holds since $2^{\aleph_0}\ge\aleph_1$, but the lower fails. With targets
$2,\aleph_1$, every triple coloring has a red triple or is entirely blue.
Again the upper arrow holds, and all-blue pairs refute the lower one.

The classical stepping-up lemmas \cite{EHR} cover all finite targets
and also $r\ge4$ with an infinite target \cite[\S24]{EHMR}.
See Komj\'ath \cite[p.~419]{Kom} and Gupta's Lean proof for finite
targets \cite{Gupta}. Erd\H{o}s and Hajnal \cite[p.~20]{EH} singled out
pairs with one singular target and all others finite. In Theorem A,
$\cf\chi>2^{\aleph_0}$ puts our example outside the range
$\cf\chi\le 2^{|J|}$ for $\lambda=\chi$ in Yi Yu's abstract \cite{YuPairs}.
See also \cite{YuHigh,YuMixed} for higher arities and several infinite targets.

Juan Rusakiewicz \cite{Rus} previously proved in Lean that $\AP$ is
independent of ZFC assuming the consistency of ZFC with a
$\theta_{18}(\kappa)$-supercompact cardinal $\kappa$, where
$\theta_0(\kappa)=\kappa$ and $\theta_{i+1}(\kappa)=2^{\theta_i(\kappa)}$.
He used the large-cardinal hypothesis for the negative direction,
realizing the pattern (1) at a singular strong limit.
Theorem A removes this hypothesis from the independence result.
Consistency of ZFC alone suffices. In our extension
$2^{\aleph_2}=\chi^+$, so $\chi$ is no longer a strong limit.

Shelah and Stanley \cite{SS} study pair relations after adding Cohen
sets. Here the same extension must also give the triple relation.
The intersections of supports are related to higher-dimensional
$\Delta$-systems \cite{LH}. We track how a shared coordinate can depend
on the last vertex as it moves from one block to another.
The passage from $\cf\chi$ to $\chi$ in
\sect{27} is related to Shelah's canonization of pairs of blocks
\cite[Lemma~1.1 and Theorem~1.2]{Shelah}.

\pp{Organization}
Section~\ref{model} gives the forcing and the bad pair coloring.
Sections~\ref{replication}--\ref{assembly} prove the triple
relation by replication and symmetry. Sections~\ref{positive}
and~\ref{verification} prove Theorems B and C, respectively.
Section~\ref{verification} also describes the \href{https://github.com/spiderduckpig/erdos-1167-lean/tree/8b48ac697a0c833dfc2208822f7a26a68001286f}{Lean formalization}.

Smaller conditions are stronger. For background see \cite[Chapters 9, 14, 15 and 27]{Jech}.
\clearpage

\section{The forcing and the pair coloring}\label{model}

\subsection{The pair lemma and the ground model}\label{p:3}
\stated{Lemma 1} If $\tau^\omega=\tau$ for an infinite cardinal $\tau$, then
\[
                      \tau^+\ra(\tau^+,(3)_{n<\omega})^2 .
\]
Give the blue color the code zero and the other colors positive
integer codes. Suppose there is no blue $\tau^+$-set. Collect a maximal blue
clique. At each subsequent stage, for every finite or countable
list of previously collected points with prescribed positive
colors, collect a maximal blue clique in the set of points off
the list satisfying the prescriptions. Include the empty list.
Use unions at limits and run for $\omega_1$ stages. At most
$\tau$ points are collected. Every countable list from the
union is present at a bounded stage.

To see the size bound, a set of size at most $\tau$ has at most
$\tau^\omega=\tau$ prescribed lists and each clique has size
at most $\tau$. Also $\omega_1\le 2^{\aleph_0}\le\tau$.

Fix a point outside the union. Recursively for $\omega_1$ steps, prescribe
to each previously chosen vertex its color to that outside point.
The outside point is eligible. By maximality some vertex in
the stored clique sees it in a positive color. Choose that vertex.
The color of any pair selected this way is the earlier vertex's
color to the outside point. Some positive color occurs at least
three times, proving the lemma.\proofend

\pp{A stationary set with no reflection} Let $W$ satisfy GCH and have a stationary
$S\subseteq\theta\cap\{\delta:\cf\delta=\omega\}$ disjoint from
some club in each nonzero limit below $\theta=\aleph_2$.
Here a club is a closed unbounded set and stationarity means
meeting all clubs in $\theta$.

One can take $W=\LL$ by Jensen's square theorem~\cite[Theorem~27.1]{Jech}.
Here we use $\square_{\aleph_1}$, a coherent sequence of clubs
on the nonzero limit ordinals below $\aleph_2$, of order types
at most $\omega_1$. Coherence means that at each accumulation
point the corresponding club is the initial segment up to that point.
For $\omega_1<\delta<\theta$ of cofinality $\omega$ use the
order type of the square club $C_\delta$, at most $\omega_1$.
It is regressive on a stationary set, hence constant on a
stationary $S$ by pressing down. At a limit of uncountable
cofinality below $\theta$, the accumulation points of its
square club form a club. At most one belongs to $S$, since
coherence makes their club order types strictly increase.
Remove an initial segment if necessary. At a limit of countable
cofinality use a cofinal $\omega$-sequence of successors.

This suffices for the relative consistency input~\cite{Jech}. We work
in $W$ until a generic extension is explicitly indicated.

\subsection{A product with widely spaced levels}\label{p:4}
All cardinals in this definition are computed in $W$. Put
$\chi=\aleph_{\omega_2}$. For $i<\theta$ let
\[
 \rho_i=\big(\max\{\theta,\sup_{h<i}\nu_h\}\big)^+,\quad
 b_i=\rho_i^+,\qquad \nu_i=b_i^+ .
\]
These sequences increase cofinally in $\chi$. Indeed each index
in the aleph enumeration stays below $\omega_2$ by regularity,
and $\theta$ strict increases cannot stay bounded there. Set
\[
 M_i=\max\{\chi^{++},\sup_{h<i}D_h\},\qquad
 D_i=\beth_{100}(M_i)^+,\qquad D=\sup_{i<\theta}D_i ,
\]
where $\beth_0(a)=a$ and $\beth_{n+1}(a)=2^{\beth_n(a)}$.
Thus $D$ is strong limit of cofinality $\theta$ in $W$.

Use the set forcing
\[
 Q\times R=\Ad(\theta,\chi^+)\times
                  \prod_{i<\theta}\Ad(\nu_i,D_i).                    \tag{2}
\]
Here $\Ad(\xi,\delta)$ consists of binary assignments on
subsets of $\delta\times\xi$ of size $<\xi$, ordered by extension.
All factorizations refer to these ground orders. A position specifies a factor and a bit of that factor. At any
infinite regular cut $\xi$ each condition uses fewer than $\xi$
positions through that level, i.e., in all factors indexed by
regular cardinals at most $\xi$. For $\xi>\theta$ this uses regularity and the fact
that there are only $\theta$ higher levels in (2). The separate
level bounds therefore suffice. Every fixed partition of the
positions into two pieces gives a direct product.

\pp{Preservation} At a ground infinite regular $\xi$ the part strictly above it is
$<\xi^+$-closed. Force with that part first. There are no new
sequences of ordinals of length at most $\xi$, and
$\xi^{<\xi}=\xi$ still holds. The part through $\xi$ has the
$\xi^+$-chain condition by the generalized delta-system lemma
\cite{Jech} and thinning to a common assignment on the root. This
bounds the possibilities at each entry of a name for a sequence
of length $\xi$ by $\xi$ ground values. Such a sequence cannot
be cofinal in a larger ground regular.

\subsection{The powers and the cuts}\label{p:5}
A changed cofinality would shorten a ground regular cofinality
to some smaller regular $\xi$ of the extension, itself regular in
the ground model. \sect{4} excludes this. Regular cardinals are
therefore preserved, as are singular cardinals by taking suprema.
The same proof works for any initial product. The whole product
is $<\theta$-closed, hence adds no sequences of ordinals of
length $<\theta$. In particular CH holds, $\theta^\omega=\theta$
and Lemma 1 applies at $\tau=\aleph_1$. The two cardinals
$2^{\aleph_0}$ and $2^{\aleph_1}$ keep their ground values.

\pp{The power of $\chi$} Each condition of (2) uses at most
$\chi$ positions. The generalized delta-system lemma and
$(\chi^+)^\chi=\chi^+$ in $W$ give the $\chi^{++}$-chain
condition. The number of conditions is at most
$D^\theta\le 2^D=D^+$ in $W$. Indeed the factor at $\nu_i$
has size $D_i$ by GCH, and $Q$ has size $\chi^+$.
Names for subsets of $\chi$ can thus be given by at most
$\chi^+$ labeled conditions, with at most
$(D^+)^{\chi^+}=D^+$ possibilities.

In the extension distinct generic rows at level $\nu_i$ give
$2^{\nu_i}\ge D_i$. Hence $2^\chi\ge D$, and equality is
impossible by K\"onig's theorem since $\cf D=\theta\le\chi$.
Thus $2^\chi=D^+$. In fact $2^\theta=\chi^+$ and
$2^{\nu_i}=D_i$. For each of these regular levels $\xi$ the
front through $\xi$ has size at most the displayed value $a$
by $a^\xi=a$ in $W$. After the closed tail the same count
holds and the $\xi^+$-chain condition suffices to count names.

\pp{Cuts for enlarging a block} Write
\[
                    P_i=Q\times\prod_{h<i}\Ad(\nu_h,D_h).
\]
This forcing has the $b_i$-chain condition by the cut at
$\rho_i$, and forces $\rho_i^\omega=\rho_i$ by closure.
Consequently Lemma 1 applies to $b_i$ there. The remaining
levels are $<\nu_i$-closed. The number of positions strictly
below $\nu_i$ is at most $M_i$.

\subsection{Ladders that guess intervals}\label{p:6}
Force first with $R$. It adds no ordinal sequences of length at
most $\theta$, so $S$ is still stationary and
$\theta^{<\theta}=\theta$. Force next with $Q$. Use disjoint
positions for a binary row of length $\theta$ called $v_x$
for each $x<\chi$, and for a binary array on $\delta\times\delta$
for each $\delta\in S$. Read the ones of the latter as a graph
\[
           i_0<a_0<i_1<a_1<\cdots<\delta,\qquad
           \sup_n i_n=\delta,\qquad i_n\mapsto a_n .
\]
Use a fixed such graph at $\delta$ if the generic array is not
of this form. Call the resulting graph a ladder.

\pp{Guessing} Every function $a$ on an unbounded
$I\subseteq\theta$ satisfying $i<a(i)<\theta$ contains a ladder.
Indeed, given names and a condition forcing the hypotheses,
form a tree of stronger conditions indexed by finite sequences
of requests in $\theta$. For each next request decide some
$i\in I$ greater than the request and all earlier values on
that path, and decide $a(i)$. On a club of $\delta<\theta$
the choices for sequences from $\delta$ lie below $\delta$,
as do the indices of all ladder arrays touched by these
conditions and the starting condition. This is closure under
finitely many arguments with $<\theta$ outputs per input.

Take such a $\delta\in S$ and use requests increasing cofinally
to $\delta$ in $\omega$ steps. The union condition has not
touched the array at $\delta$. Prescribing that whole array,
of size $<\theta$, makes its ladder the graph just obtained.
This proves the assertion by density even for names depending
on the ladder arrays.

\pp{Local thinning} For each $k<\theta$ retain tails of the
ladders below $k$ so that their closed intervals $[i_n,a_n]$
are point-finite. Induct on $k$, allowing any lower bound
$l<k$ and treating just $l<\delta<k$ with intervals above $l$.
At a successor add at most one ladder, whose own intervals
are disjoint. At a limit use a club avoiding $S$, starting
with $l$ followed by club points above $l$. Work independently
in its open gaps by induction. Every required ladder index is
in a gap, and all retained intervals stay inside their gap.

\subsection{The pair countercoloring}\label{p:7}
For $i<k$ let $s(i,k)$ be the successor of the maximum of $i$
and the right ends of the retained intervals starting at $i$
for this $k$. It is at most $k$. For fixed $j<k$ only finitely
many $i<j$ have $j<s(i,k)$, by point-finiteness. In increasing
order assign integers $n_k(i)>0$ so that
\[
                 i<j<s(i,k)\quad\Longrightarrow\quad
                 n_k(i)\ne n_k(j).
\]
For any $I,a$ as in \sect{6}, at every sufficiently large $k$
some $i\in I\cap k$ has $s(i,k)>a(i)$, by the guessed ladder.

Partition $\chi$ into successive blocks $V_i$, $i<\theta$, of
sizes increasing cofinally to $\chi$. Color all pairs blue
except that for $x\in V_i$, $y\in V_k$, $i<k$, give color
$n_k(i)$ when
\[
                  v_x(k)=1,\qquad v_x|[s(i,k),k)=0 .              \tag{3}
\]
A nonblue triangle would have indices $i<j<k$. Its first row
has a one at $j$, forcing $j<s(i,k)$, so its last two edges
cannot have the same color.

\pp{Row density} For any final $X\subseteq V_i$ of size
$>\theta$ there is $a(i)\in(i,\theta)$ such that for every
$a(i)\le s\le k<\theta$ some $x\in X$ has a one at $k$ and
zeros on $[s,k)$. Below any condition forcing the size, take
$\theta^+$ extensions witnessing distinct possible members $x$.
Thin their domains to a delta-system with a common root
assignment, and to a common strict bound $a(i)$ on the indices
used by each condition on its own row. The root extends the
initial condition. Below it, given $s,k$ and any strengthening,
choose a witness whose petal misses the strengthening and whose
row it does not touch. We can unite the conditions and prescribe
the indicated bits. Density for each $s,k$ gives the assertion.

A blue $\chi$-set would meet unboundedly many blocks in
$>\theta$ points. Take these indices as $I$ with their bounds
$a(i)$, and a sufficiently late occupied $k$. The ladder gives
$i$ with $s(i,k)>a(i)$, hence a nonblue edge by (3). This
proves the negative arrow in (1).\proofend

\section{Replication with prescribed endpoints}\label{replication}

\subsection{The local forcing problem}\label{p:8}
The difficulty in enlarging a representative is the order of the
quantifiers. We have to choose a condition on a pair now. The
names and the assignments imposed by later representatives will
specify the boundary of the desired group only afterwards. In
this section we prove a statement uniform over those boundaries.

Work in $W$. Write $P$ for a low forcing,
$b>\theta$ regular and $\nu>b$ regular. Assume $P$ has the
$b$-chain condition and preserves $\theta$ and the regularity
of $b$. Require that $P$ force
\[
        \theta^\omega=\theta,\qquad
        b\ra(b,(3)_{n<\omega})^2 .
\]
\sect{5} supplies these assumptions for $P_i,b_i,\nu_i$, also
below a starting low condition.

\pp{Positions} For $0\le k\le3$ take a set of symbols of arity
$k$, each with a fixed regular level $\xi\ge\nu$. A position
is a symbol applied to an increasing $k$-tuple of vertices.
A symbol of arity zero gives just one position. The high forcing
$\HC$ consists of partial binary assignments using fewer than
$\xi$ positions through every infinite regular $\xi$. All
vertex sets in this part have size $<\nu$. Unions of $<\nu$
compatible high conditions in $W$ are allowed.

\pp{Templates} Take names, in $P\times\HC$, for
\[
                F(x,y,z)\in\omega,\qquad L(x,y)<\theta
                  \qquad(x<y<z).
\]
Each uses only $P$ and high positions on subtuples of its
arguments, including constants. Its rule is the same under
increasing renaming. Fix a high assignment $c$ on constants
and one-argument positions, using the same restriction at
each vertex. Assume that under $c$ on four ordered vertices
the four $F$-values cannot all be the same positive integer.
There is no restriction on triangles of $L$.

\pp{Decision over $P$} By strengthening only the high condition
one can equate each of $<\nu$ such values to a fixed $P$-name.
For each question build a maximal antichain in $P$. Whenever
possible start with a low condition incompatible with previous
choices. Strengthen it and the current high condition to decide
the value. Record the low extension and keep the high extension
cumulatively. There are $<b$ choices per question. The low
antichain with its answers gives the required name. Unions
are taken only on the high side.

\subsection{The replication lemma}\label{p:9}
\stated{Lemma 2} There is a high condition $d$ on two formal
vertices, including constants and extending $c$, that decides
$L$ over $P$ with value the $P$-name $q$, with the following
property.

Let $B$ have order type $b$, followed by a nonempty set $E$
of at most $\theta$ endpoints. Only use tuples containing at
most one endpoint. For each symbol $s$ of positive arity
choose any equivalence relation $\sim_s$ on $E$, identifying
\[
                    s(\vec x,e)=s(\vec x,e')
                         \quad\text{if }e\sim_s e'
\]
for a fixed preceding tuple $\vec x$ in $B$. Make no other
identifications. Evaluate a name on a tuple using the images of
its positions. Call $A$ a boundary if it is a high condition using
positions involving at most one point of $B$. Its restriction
at any such point together with $E$ must be the same under
renaming the point. Let $A$ extend every copy of $d$ at
$(x,e)$ for $x\in B,e\in E$.

For every such choice and any $p\in P$, some strengthening of
$(p,A)$ forces that a $P$-name $X\subseteq B$ has size $b$ and
\[
 \begin{array}{ll}
 F(x,y,z)=0 & (x<y<z\text{ in } X),\\
 F(x,y,e)=0 & (x<y\text{ in }X,\ e\in E),\\
 L(x,y)=q   & (x<y\text{ in }X).
 \end{array}                                                       \tag{4}
\]
In particular $d$ is chosen \emph{before} the possible
identifications, extra boundary commitments and low condition.

\pp{Two projection rules} A statement about specified names in a direct factor, involving
only values, membership, and bounded tests on ground indices,
projects to that factor. A contrary decision there would
combine with the omitted part. For (4) take a $P$-name for
a set of size $b$ as witness. Its size can be guaranteed by a
$P$-name for an enumeration or by preservation of $b$.

Indeed, force high first. It adds no sequences of ground objects
of length $\le b$, so $P$ still has the $b$-chain condition.
Nice $P$-names for subsets of $b$ use at most $b$ ground
descriptors and belong to $W$. Thus whenever a witness exists
one can strengthen to use such a name.

\subsection{An auxiliary order for the obstructions}\label{p:10}
Suppose Lemma 2 fails. Then for each deciding pair $(d,q)$
there is an endpoint set with equivalences, a boundary $A$
and a low condition $r$ under which (4) is impossible.
Otherwise the witness would be available as in \sect{9}.
We will choose one such obstruction at each stage $\beta<b$.

In the auxiliary order the new endpoint set is placed
\emph{before} all previously chosen sets. Keep one inner
vertex $u$ before all these sets, in the order
\[
                 u\quad E_\beta\quad\cdots\quad E_1\quad E_0 .
\]
There is no need to order the points within $E_\alpha$.
A tuple may use at most one point of each set. If its last
argument belongs to $E_\alpha$, use exactly that set's
equivalence relation for the symbol and the specified prefix.
Earlier arguments are kept distinct. On any four points
from different sets, allowing $u$ as well, the positions form
an ordinary four-vertex system. No positions in this restriction
have been merged. Therefore the four-vertex hypothesis holds.

Use one cumulative high condition. At stage $\alpha$ record
the value $q_\alpha$, the low obstruction $r_\alpha$, the set
$E_\alpha$ with its equivalences and the boundary $A_\alpha$
on $u,E_\alpha$. Require this boundary there and also with any
subsequently inserted inner vertex in place of $u$.
For $\alpha<\beta$, $s\in E_\alpha$ record a $P$-name
$g_s(\alpha,\beta)$ such that the high condition decides
\[
                  F(u,e,s)=g_s(\alpha,\beta)
                         \qquad(e\in E_\beta).                     \tag{5}
\]
Require the same equation when any still later insertion
replaces $u$. Our key invariant in $P$ alone is
\[
 r_\alpha\in G_P,\quad q_\beta=q_\alpha
       \ \Longrightarrow\
   (\exists s\in E_\alpha)\ g_s(\alpha,\beta)>0 .                   \tag{6}
\]
Here $G_P$ denotes the low generic filter.

Start with $c$ at $u$ and on constants. At limits use unions.
The full construction uses at most $b$ vertices and $b$ high
conditions, both below $\nu$. We give the successor step in \sects{11}{12}.

\subsection{A forward search for the next obstruction}\label{p:11}
At stage $\beta$ provisionally call the old inner vertex $w$.
Insert $b$ ordinary vertices $y_\xi$ in increasing order before
$w$, which remains before all the old endpoint sets.
At each insertion copy every assignment involving $w$ to
the new $y_\xi$, retaining all the old assignments too.
This is consistent because $y_\xi$ is fresh and, if an old
endpoint is last, its equivalence is unchanged. Use unions
at limits.

By \sect{8} strengthen the high condition at step $\xi$ to
decide over $P$
\[
 \begin{aligned}
 L(y_\xi,w)&=l_\xi,\\
 F(y_\xi,w,s)&=h_s(\xi)       &&(s\in E_\alpha,\ \alpha<\beta),\\
 F(y_\eta,y_\xi,w)&=k(\eta,\xi) &&(\eta<\xi).
 \end{aligned}                                                     \tag{7}
\]
Keep this record. These decisions will hold with any later
$y_\zeta$ substituted for $w$. No new obstruction needs to
be imposed during this search.

\pp{Exceptional indices} In the low extension the pair
coloring $k$ has no positive monochromatic triangle. Otherwise
its three vertices with $w$ give a forbidden four-set by (7).
Indeed any low condition witnessing such a triangle combines
with the one provisional high condition. For $\alpha<\beta$
consider in the low extension
\[
 T_\alpha=\{\xi<b:r_\alpha\in G_P,\ l_\xi=q_\alpha,\
                       (\forall s\in E_\alpha)\ h_s(\xi)=0\}.
\]
Each has size $<b$. Otherwise choose a low name for a
$k$-blue subset of $T_\alpha$ of size $b$ by the pair arrow.
On this set (7) and copying give all three requirements of
(4) for the old $E_\alpha,q_\alpha$. Each $y_\xi$ inherited
the old $A_\alpha$ from $w$. Project onto just the positions
of the forward vertices and $E_\alpha$, using the fixed low
witness. The result contradicts the obstruction for
$r_\alpha,A_\alpha$. The low condition can be strengthened
below $r_\alpha$ since it forces its membership in the filter.

\subsection{Insertion and contradiction}\label{p:12}
Return to $W$. By regularity, $P$ forces that
$\bigcup_{\alpha<\beta} T_\alpha$ is bounded in $b$. The $b$-chain condition gives a single ground
bound by taking an antichain deciding a bound. Choose $\xi$
above it and return to the step-$\xi$ record. Discard positions
involving $y_\eta$ for $\eta<\xi$. Its projection to
$y_\xi,w$ and constants is a condition $d$ deciding $L$ with
value $l_\xi$.

\pp{Insert the obstruction now} Choose the obstruction for
$(d,l_\xi)$. Use $y_\xi$ as the new $u$ and the whole new
$E_\beta$ in place of $w$. Copy assignments involving $w$ to
every new endpoint and impose $A_\beta$. On $u,w$ alone this
works since $A_\beta$ extends the copies of $d$. Every
remaining position involving $w$ has an old endpoint after
$w$, so distinct new endpoints give distinct positions there.
Only the \emph{last} argument can be identified. No such
position conflicts with $A_\beta$.
The inherited copy at $y_\xi$ extends the old outer condition.
Decisions (7) transfer on each individual triple, yielding
(5) with $g_s(\alpha,\beta)=h_s(\xi)$. Our choice of $\xi$
gives (6).

\pp{Contradiction} In the final high condition all (5) hold, including their
copies on the vertices inserted later. Some low condition forces that $b$ many
$r_\alpha$ belong to the generic. Otherwise a uniform ground
bound works as before, impossible since $r_\alpha$ forces its
own membership. Thin in that extension to $b$ indices with
common $q_\alpha$, possible since $\theta<b$. For each
$\alpha<\beta$ choose $s_{\alpha\beta}\in E_\alpha$ with
$n_{\alpha\beta}=g_{s_{\alpha\beta}}(\alpha,\beta)>0$.
For $\alpha<\beta<\gamma$ we cannot have
\[
 n_{\alpha\beta}=n_{\alpha\gamma}=n_{\beta\gamma},
       \qquad s_{\alpha\beta}=s_{\alpha\gamma}.
\]
Indeed take $u$, any point of $E_\gamma$, $s_{\beta\gamma}$
and $s_{\alpha\beta}$ in (5). This gives a forbidden four.

Remove the least remaining index and split by its outgoing
$(n,s)$, intersecting at limits. Inside a part, $n$ cannot
recur on any edge by the displayed prohibition. Number each
$E_\alpha$ by ordinals below $\theta$. No branch has length $\omega_1$, because the successive choices of $n$
would give distinct positive integers along the branch.
A branch at a countable stage is determined by its previous
pairs of choices, and its intersection part is fixed.
At most
$\omega_1\theta^\omega=\theta$ points are removed, yet each
point must be removed, a contradiction proving Lemma 2.\proofend

\section{Supports of names for triples}\label{supports}

\subsection{Records of deciding antichains}\label{p:13}
Suppose $(a_0,p_0)\in Q\times R$ forces that $f$ colors the
triples of $D^+$ by integers $\ge0$ without any four-set of
constant positive color. Give the name a default value off
this condition. The rest of the proof of Theorem A takes
place in $W$ unless an extension is specified.

Choose a labeled maximal deciding antichain for each triple.
By \sect{5} each uses at most $\chi^+$ conditions on at most
$\chi^+$ positions altogether. Enumerate those positions
without repetition. A \emph{slot} is one position in this
enumeration, specified by its index. Its \emph{address} is the actual
forcing coordinate. We must know whether two slots have the same
address even when their triples share one or two vertices.

On every increasing tuple of length at most six, record the
following information for all its triples.
\begin{itemize}
\item[$\bullet$] Record each antichain, expressed in slot indices,
with labels and the level of each slot.
\item[$\bullet$] For positions of $Q$ and positions in the
starting condition mark their actual identities. Mark no others.
\item[$\bullet$] Record every equality of positions between
slots, including slots of overlapping triples.
\end{itemize}
There are at most $2^{\chi^+}=\chi^{++}$ records. The marks
use at most $\chi^+$ possible addresses. Recording all high
addresses could exceed this bound.

\pp{End homogeneity} There is a sequence of order type $D+1$ on which each record
is independent of the last point once its predecessors in the
tuple are fixed. To see this, in any remaining set choose its
least point, remove it and partition the rest by all records
using earlier selected points, this point and a prospective
last point. Continue in each part and intersect along histories
at limits. At height $\alpha<D$ a history has at most
$\max(\aleph_0,|\alpha|)$ entries, each with $\le\chi^{++}$
choices. There are fewer than $D$ histories at that height
since $D$ is strong limit in $W$. At most $D$ points are ever
chosen below height $D$. An unchosen point follows a branch
all the way to $D$, supplying also its last point $*$.

Although a configuration can have many vertices, the union
of its slot sets is determined by the individual records and
pairwise comparisons. This is why six points suffice.

\subsection{Uniform blocks and essential vertices}\label{p:14}
Divide the sequence before $*$ into consecutive reservoirs
of sizes $D_i$. Shrink to blocks $A_i$ of order type at least
$M_i^{++}$ such that each record depends only on the ordered
list of block indices, with a separate status for $*$. End
homogeneity is preserved.

\pp{Six passes} Regard each block pattern as indexing a function
on its block subtuples. In a single pass treat each function
at its largest remaining variable block $i$. Color tuples of
one through six points there by the values of all applicable
functions for all smaller-block choices. Include the original
patterns as list indices, including the indices of blocks
previously eliminated. At most $M_i$ entries are needed since
the total size of earlier reservoirs is at most $M_i$, giving
at most $2^{M_i}$ colors.

Simultaneously in each block thin to homogeneity and replace
each function treated there by its value as a function of the
remaining arguments. Smaller blocks are shrunk on the same pass,
which preserves these identities. Six passes exhaust every
pattern. To keep $\kappa=\beth_a(M_i)$ points, $a\ge2$, on
one pass, $\beth_{a+7}(M_i)$ points suffice by
$(\beth_5(\kappa))^+\ra(\kappa^+)^6_\kappa$~\cite{Jech}.
Encode subtuples into the six-tuple color and leave spare points
at the end to pad shorter tuples. Thus 100 iterations in the
initial bound are ample.

\pp{Essentiality} Fix a slot in a given triple pattern.
An argument other than $*$ is essential if changing it alone
can change the position. Then every such change alters the
position, by comparing two realizations. The position depends
only on its essential arguments. For two realizations agreeing
there, decrease coordinates in order to their coordinatewise
minimum, then increase in reverse order to the second tuple.

If two slots give the same position, their sets of essential
vertices coincide. Otherwise replicate the combined pattern
with room to move one disputed vertex. Moving it preserves the
comparison, yet changes only one position. Also an essential
vertex in $A_i$ forces level at least $\nu_i$. Holding other
arguments fixed with a gap of size $M_i^+$ gives too many
distinct positions for any lower level.

\subsection{Identifications at the last vertex}\label{p:15}
Strip each slot down to its ordered essential arguments.
When two descriptions agree for one common realization of
these arguments, they agree for all. Place their unused
arguments, or dummies, in the original joint order and use
\sect{14}. Their individual placements do not affect the values.
If a given comparison lacks gaps, first realize its pattern
with room and compare there. Thus descriptions give symbols
on their essential arguments. Distinct symbols or distinct
lists of essential vertices give distinct positions.

Fix a block $i$. Consider slots on triples ending in $z\in A_i$
whose predecessors are in blocks through $i$. Change $z$ to
an endpoint in a later block or to $*$. For one such endpoint,
slot identities, comparisons with each other and with fixed
earlier slots, and earlier essentiality are preserved by end
homogeneity. To check earlier essentiality compare two copies
with the same last vertex.

\pp{Inessential terminal} If $z$ is inessential the address is
unchanged. Compare it at two choices in $A_i$ and move the
larger choice to the endpoint.

\pp{Essential terminal} For each symbol represented with $z$
essential and last, use that representation to move it. Its
address at an endpoint is independent of the choice of such
a representation by the common-endpoint comparison.
For two endpoints $e<e'$ below $*$ suppose any transported addresses
$T(e),U(e')$ agree, with their respective prefixes understood.
Then
\[
                T(e)=U(*)=T(*)=U(e').
\]
Indeed move $e'$ to $*$ in the comparison. Vary $e$ within
its block with $*$ fixed. The address $T(e)$ remains the same.
Compare two such choices and move the larger one to $*$.
Now returning the two slots at $*$ together to a fresh $z$
shows that their symbols and earlier essential arguments agree.

When the second endpoint is $*$ itself, the same variation of
$e$ proves the common-symbol conclusion directly.
If $T(e)=T(*)$, then $T(e)=T(e')$ at every later endpoint,
again by moving the last point in the comparison. Equality
with $*$ is uniform throughout a block and over realizations
of the prefix by block homogeneity. Thus for each symbol all
endpoints before a cutoff are distinct and the rest coalesce
with $*$. This includes the case that only $*$ is in the last
class. These are among the identifications allowed in \sect{9}.

\subsection{Insertion before the last point}\label{p:16}
For the first construction keep a sequence of representatives
in increasing order, followed by the single terminal $*$.
Record every assigned high position by an expression in slots
of triples on these vertices, or as a starting position.
Dummy vertices may be used. They are placed before the next
insertion. Terminal expressions always have $*$ physically
last. Initially just the starting assignments occur.

\pp{Insertion} To insert $y$ after all earlier representatives
and dummies, keep the old positions and copy expressions
ending in $*$ to the same expressions ending in $y$. End
homogeneity preserves every comparison in the copied list,
including with nonterminal positions. A collision of a new
copy with an old terminal expression also causes no conflict.
Indeed $T(y)=U(*)$ implies $T(y)=T(*)$ by varying $y$ in
its block and using the two-choice argument in \sect{15}.
The old assignments at $T(*)$ and $U(*)$ therefore agree.
Starting positions are respected by the marks.

\pp{Two insertions} We use two fresh points $y<z$ in the same
block. Take the copies at $y$ and $z$ of the old terminal
expressions without making any decisions between insertions.
Retain old nonterminal assignments. In this working copy
we may omit the old expressions at $*$, since $z$ temporarily
plays that role. No new position genuinely involving both $y,z$
has yet been assigned. Each old expression uses at most one.
On single-vertex symbols in this block the restrictions at
$y,z$ agree under renaming. Indeed a position essential in $y$
can only be supplied by a $y$-copy, whose corresponding $z$-copy
gives the same comparison there, and conversely.

\pp{Return} After making decisions on actual slots of this
system, replace $z$ by $*$ on the newly extended list.
Expressions independent of $z$ can use a dummy before it.
All slots varying with $z$ that we retain are expressed with
$z$ last. End homogeneity therefore preserves comparisons,
levels and all decisions on the indicated names. In particular
the $z$-copies of \emph{every} old terminal expression restore
the whole old condition. The next insertion can proceed, even
in the same block, with all new terminal decisions in force.

\subsection{From a representative to a group}\label{p:17}
Reserve an interval before each representative $y\in A_i$,
disjoint from the intervals of the others, with room for
$\chi^{++}$ vertices. Leave ample spare gaps for dummies.
The construction uses at most $\theta$ representatives per
block, and $\le\chi$ copies. The sizes in \sect{14} allow such
a schedule even if the representatives form an ordinal longer
than $\theta$ of cardinality $\theta$. One can preassign
$\theta^+$ successive intervals and use an initial segment.

To make a fresh group $B$ of $b_i$ copies, insert it after
previous groups for $y$ and before $y$. Copy every current
assignment essential in $y$ to each member of $B$. Use the
actual block pattern of each slot, treating $*$ as fixed.
Renaming preserves every comparison on the essential vertices.
Dummy positions may be adjusted as in \sect{15}. Different fresh
vertices give disjoint new positions, and no old position had
two of these vertices essential. No position below $\nu_i$
changes. At each affected level $\xi\ge\nu_i$ the union of
$b_i<\nu_i$ copies is allowed.

\pp{The boundary seen by a new group} Use the symbols of the local templates on the fresh group and
later representatives as endpoints. Their arguments on the
group are essential, including when the terminal has been moved
out of the block. \sect{15} gives exactly the permitted endpoint
identifications. The restriction just after copying therefore
involves at most one member of $B$ at a time. It is uniform in
that member, as every copy came from $y$. Any prior assignments
on positions common to all copies are part of this boundary.

\pp{Unused positions} A symbol can have its last essential
argument followed by a dummy in every triple in which it
occurs. Such a symbol is used on internal vertices, but its
formal endpoint instances are read by no test. Give them
separate formal positions at the same levels, fill any required
boundary there and project them away after applying Lemma 2.
The witness is a low name. Similarly at a temporary $z$, keep
new commitments on $z$-dependent positions only if a test uses
them with $z$ physically last. A discarded commitment is absent from the retained rules, whose
decisions project by \sect{9}. Always retain the earlier
$z$-copies of \sect{16}. No discarded artificial position is
needed to transport a decision.

\section{Constructing a blue set of triples}\label{assembly}

\subsection{Testing the possibility of a secondary color}\label{p:18}
Use the blocks and slot representation from \S\ref{supports}.
There are two rounds in the ground model. In the first we make
enough choices of representatives to cover every possible low
generic. In the second we enlarge all of them in the same order.
Selection of a path by the generic can then be interpreted after
both rounds are complete.
Maintain a single cumulative condition $p$ of $R$ starting
at $p_0$. First we produce representatives in increasing
order. At block $j$, one attempt has as input a designated
history $(x_i:i<j)$ of representatives of earlier blocks and
a condition $a\le a_0$ in $Q$. Other representatives may
already have been inserted, even at block $j$.

Insert fresh $y<z$ in $A_j$ with $z$ the temporary terminal.
Let $m$ be the resulting working $R$ assignment before any
further decisions. For each $i<j$ split the positions of the
antichain for $f(x_i,y,z)$ into sets
\[
 \begin{aligned}
 U_i&=\{\text{positions in which }x_i\text{ is essential}\},\\
 V_i&=\{\text{all remaining positions of this antichain}\}.
 \end{aligned}
\]
Here $V_i$ is local notation unrelated to the blocks in \sect{7}.
By \sect{14} all $U_i$ are in $R$, disjoint from one another and
from every $V_h$. They also avoid the symbols of internal triples
at block $j$. Essentiality is a property of the position, even
across different triples.

\pp{The indicator} On $V_i$ alone define $L_i(y,z)=1$ if
some positively labeled antichain member $w$ satisfies both
\[
       w|V_i \text{ belongs to the generic on }V_i,\qquad
       w|U_i \text{ is compatible with }m|U_i .                     \tag{8}
\]
Otherwise set it to zero. The second test is a fixed ground
comparison. An actual generic on $U_i$ is not queried. We call $m|U_i$ the \emph{mask} for $i$.
A zero certifies blue for every private assignment extending that
mask. This implication is the one we will use after replacing
$x_i$ by any of its copies.

Transport this rule to other ordered pairs in $A_j$ with the
same antichain indices and the same ground answers to the
compatibility tests. Write $L$ for the vector of the $L_i$.
It takes values in $\theta$ after coding. Indeed $j<\theta$,
$2^{|j|}\le\theta$ in $W$ and the product adds no new such
vectors. A transported test will apply to earlier copies once
we check their masks in \sect{22}.

\subsection{Choosing one representative}\label{p:19}
Apply Lemma 2 with the cut $P_j,b_j,\nu_j$. Restrict $P_j$
below the original starting condition on its positions.
Use the internal triple template $F=f$ on $A_j$ and the
retained pair template $L$ from \sect{18}. For these two rules
all positions below $\nu_j$ are fixed actual low positions.
All others are high symbols with arguments from the block
alone, or high constants. Include the starting high positions
as constants. Impose as $c$ the common constant and
single-vertex assignments in $m$ on these symbols.

These assertions follow from \sects{14}{16}. In particular there
are no prior assignments requiring both fresh vertices.
The internal four-point condition follows by realizing each
four-point configuration on four actual vertices, with all
the initial positions respected. This applies also when the
abstract order in Lemma 2 is reversed. It is the finite
configurations alone that must be realized in $A_j$.

\pp{First secure replication} Put the resulting $d$ on
$y,z$, so $L(y,z)=q$ over $P_j$. All additional high positions
used here avoid the private $U_i$. Formal unused endpoint
positions are treated as in \sect{17}. Now strengthen $a$ and
just the retained $R$ positions of $L$ to decide its vector
$l$. The value lies in $W$. The full low restriction therefore
forces $q=l$, since a contrary low decision would combine
with the present high condition. No arbitrary commitments
from the description of $q$ need to be made.

\pp{Then realize the affirmative answers} For each $i$ with
$l(i)=1$, strengthen on the retained positions to get a
particular witness of (8) and include its private restriction.
This is possible since $m|U_i$ is still the entire private
restriction. The witnesses for other indices remain available.
There are $<\theta$ choices, so unions work on both $Q$ and $R$.
The resulting answer $h(i,j)$ of the triple satisfies
\[
                    h(i,j)=0\quad\Longleftrightarrow\quad l(i)=0 .
                                                                    \tag{9}
\]
Return $z$ to $*$ by \sect{16}. Record $y$, the low choice
$a'\le a$ in $Q$, the vector of colors, the initial masks,
and the certificate $d,q$. The restored $R$ condition extends
the original $p$.

\subsection{Preparing all histories}\label{p:20}
At block $j$ process every choice of one designated
representative from each earlier block. There is just the
empty history at zero. We produce sets $Y_i$ of at most
$\theta$ representatives per block. Thus the number of
histories at $j$ is at most $\theta^{<\theta}=\theta$ in $W$.
Since a history has length $<\theta$, closure ensures that the
product adds no new history from ground sets of representatives.

For one history build a maximal antichain of $Q$ below $a_0$.
Whenever possible choose $a$ incompatible with the previously
recorded entries for this history. Make the attempt of
\sects{18}{19} with a fresh representative and record its
stronger $a'$ in the antichain. Use a new representative even
between different histories. Each antichain has size at most
$\theta$ by the $\theta^+$-chain condition. All $R$
strengthenings persist throughout the construction, even across
incompatible choices in $Q$. At limits use unions in $R$.
There are at most $\theta$ attempts altogether and
$\theta<\nu_0$. This gives a single condition of $R$.

\pp{A path determined by the first factor} In any extension containing $a_0$ and this $R$ condition,
choose $y_j\in Y_j$ successively. Use the entry in the
$Q$-generic for the antichain of the already selected history.
Its recorded colors define $h(i,j)$ for $i<j$. Inserting each
later representative copied the earlier terminal assignments,
so
\[
        f(y_i,y_j,y_k)=f(y_i,y_j,*)=h(i,j)
                         \quad (i<j<k<\theta).                     \tag{10}
\]
The terminal equality holds for every pair. A monochromatic
positive triangle for $h$ gives a forbidden four-set of $f$
by adjoining $*$. By Lemma 1 on $\theta$ there is a set
$I\subseteq\theta$ of size $\theta$ all of whose pairs have
color zero.

Neither $I$ nor the entire path of representatives is needed in
$W$. In particular we have taken no union of $\theta$ many
conditions on $Q$. We next enlarge all representatives in $W$
before using any of these choices.

\subsection{Expanding the representatives}\label{p:21}
Return to $W$. Continue strengthening the common $R$ condition
in increasing order of blocks, this time changing only levels
at least $\nu_j$ at block $j$. Expand each $y\in Y_j$ with
its own designated history and certificate $d,q$. Take as
endpoints $E$ all representatives in strictly later blocks,
at most $\theta$ in all. These have yet to be expanded.

Choose a fresh group $B$ of order type $b_j$ in the reserved
interval of $y$. Copy the \emph{entire current} assignments
of $y$ individually to the new vertices as in \sect{17}, including
any commitments due to earlier expansions. The high restrictions
on the internal and retained templates with these endpoints
form a boundary as in \sect{9}. They extend copies of $d$ at
every $(u,e)$, first by the successive insertions in \sect{20}
and then by the substitutions for $y$. Identifications are
exactly as in \sect{15}. Unused formal positions may be filled
separately.

For any $r\in P_j$ below $a_0$ and the current low restriction
of $R$, Lemma 2 supplies a stronger $r'$ and high assignments,
with a $P_j$-name $X\subseteq B$ of size $b_j$ satisfying
\[
 \begin{array}{ll}
 f(u,v,w)=0 & (u<v<w\text{ in } X),\\
 f(u,v,e)=0 & (u<v\text{ in }X,\ e\in E),\\
 L(u,v)=q   & (u<v\text{ in }X).
 \end{array}                                                       \tag{11}
\]
Project to the actual positions. Include the high assignments
in the common $R$ condition. They use only these template slots,
apart from the initial copying. They have no essential vertex
from a strictly earlier block. Indeed those vertices occur only
in the deleted $U_i$, and the retained test makes no direct
commitment on them.

Repeat on fresh groups, building a maximal antichain of the
$r'$ for this $y$ by choosing each new $r$
incompatible with all previous entries.
The common low restriction stays fixed throughout this block.
Changes to shared high positions only strengthen the next
boundary, permitted by the quantifiers in Lemma 2. Each
antichain has size $<b_j$. With at most $\theta$ representatives
this takes $<\nu_j$ high steps. At level $\nu_i$ only stages
$j\le i$ make changes. The final union $p^*$ is therefore an
$R$ condition extending $p_0$.

\subsection{The three types of mixed triple}\label{p:22}
In a generic containing $(a_0,p^*)$ choose the path, $h$ and
$I$ from \sect{20}. For each $y_j$ select the group and $X_j$
given by the entry of the expansion antichain in the front
generic on $P_j$. That generic contains the low restriction
under which the antichain was maximal. The earlier decision
$q=l$ still holds. Indeed its relevant low positions were
fixed when $z$ returned to $*$ and all subsequent stages
retained the common $R$ assignments.

\pp{The mask check} Fix $i<j$ on the path. At the creation
of $y_j$ a requirement in $m|U_i$ was either independent of
the fresh $y_j,z$, or came from an earlier terminal expression
copied to \emph{both}. It could not depend on both vertices
essentially. For any $x\in X_i$ and $u<v$ in $X_j$, this
requirement holds in the corresponding slot of $f(x,u,v)$.

To see the last assertion directly, compare the slot with the
old expression that supplied the bit. If it used $z$, take its
$y_j$-copy as the source for $v$. If it used $y_j$, take that
copy as the source for $u$. In either case the source at $y_j$
survived restoration. First $y_i$ was copied to $x$, then
$y_j$ to the required new vertex. The comparison in the target
triple has the same joint block order as the original one,
with dummies moved if necessary. If neither fresh point was
used, copying at the earlier end suffices. This proves the
assertion. The retained positions are independent of $x$.

Internal triples are blue by (11). For three distinct indices
in $I$ copy (10) successively to the three vertices. For two
vertices at $i$ followed by one at $j$, copy the middle line
of (11) at $i$ with endpoint $y_j$. This fixes the $P_i$-name
$X_i$ since changes at $j$ are above its cut.

Finally $x,u,v$ as above give $L_i(u,v)=0$ by (9)--(11).
A positive antichain member in the generic at this triple
would pass (8) by the mask check. Hence every triple is blue.
The union over $j\in I$ has size $\chi$ by cofinality.
This proves Theorem A.\proofend

\section{The positive implication}\label{positive}

\subsection{Orders, gaps and targets}\label{p:23}
We prove Theorem B by locating a possible failure. In this section
$\chi,\theta$ are variable. Many cases are classical \cite{EH,EHR,EHMR}.

\pp{Reduction} Assume every singular target is a strong limit.
If \eqref{step} fails, then $r=2$, $\lambda$ is singular, exactly one
target is infinite, that target is $\lambda$, and
$\aleph_0\le |J|<\cf\lambda$. Even then, $2^\lambda=\lambda^+$
and $\square_\lambda$ together rule out failure.

We use first differences of binary strings to reduce to pairs,
then transfer a pair relation from $\cf\chi$ to $\chi$.
The clubs and the equation for $2^\lambda$ enter only in
\sects{29}{30}. Under the hypotheses of Theorem B no case remains.

A lower countercoloring is a coloring of $[\lambda]^r$ missing
every target $\kappa_j$. To refute the upper premise, use
binary strings of length $\lambda$, with an arbitrary auxiliary
well-order and also the lexicographic order. Read each
$(r+1)$-set in the well-order. Its word of length $r$ records
the lexicographic signs of consecutive comparisons as zeros
and ones. Use zero for an increase and one for a decrease.
For example, the word $01$ on a triple means that its middle
member in the auxiliary well-order is last in lexicographic order.

\pp{Monotonicity} An infinite sequence of initial ordinal type
omitting a prescribed alternating word has a lex-monotone tail.
Otherwise pairs of both signs occur in every tail. Start with
a pair of the first sign. For the next sign take a still later
pair of that sign. If the comparison to its first member has the
desired sign, append that member. Otherwise replace the current
last member by the first member of the pair and append the
second. Transitivity preserves the preceding sign since the
signs alternate. Continue to realize the forbidden word.

On a monotone sequence the gap between two strings is their
first differing coordinate. On three points the two successive
gaps are distinct, and the outer gap is their minimum. If every
$(r+1)$-set has increasing gaps and receives the lower color on
them, homogeneity at the upper target gives the forbidden lower
set. For a finite target use the consecutive gaps, taking the
left endpoints of any $r$ selected gaps and the last point.
For an infinite target take initial order type $\kappa_j$.
Any three points can be extended to the right. Thus the gap
from a point to any later point equals its gap to its successor,
even across limit indices. Append any later point to the
selected left endpoints.

\pp{Regular thinning} At a regular infinite length one can
always thin a monotone sequence to that length with increasing
gaps. At each first differing bit keep one point from the first
child and continue in the second, a tail. At limits use regularity.
This also works at a singular length if only a bounded finite
number of points is lost per step.

\subsection{Finite targets and higher arities}\label{p:24}
\pp{Only finite targets} A finite palette needs just infinite
Ramsey. For an infinite palette of size $\gamma$ the lower
conclusion follows from Erd\H os--Rado if
$\lambda>\beth_{r-1}(\gamma)$. Otherwise the upper premise
fails. Indeed
\[
             \beth_{k-1}(\gamma)\nra(k+1)^k_\gamma
                           \qquad(k\ge2).
\]
At $k=2$ color by first difference. From $k$ to $k+1$ use
binary strings on the preceding domain in lex order. Color by
the rises and falls of consecutive gaps and also, for strictly
monotone gaps, by the old color on those gaps. This uses at
most $\gamma$ colors. In a monochromatic $(k+2)$-set the two
overlapping windows force the rise and fall pattern to be
constant. Thus the gaps are strictly monotone. All their
$k$-subsets occur by the minimum rule, reversing order if
necessary. This contradicts the preceding coloring. Use
$k=r+1$ to finish, since every incremented target is at least
$r+2$.

\pp{At least one infinite target, $r\ge4$} Choose a blue
infinite target and any distinct color red. Give red to the
alternating word starting with zero and blue to other
nonconstant words. On constant words use the lower
countercoloring for increasing gaps. On other gap lists
$a_0,\ldots,a_{r-1}$ give red precisely when
$a_1>a_2<a_3$, blue otherwise.

On a red $(r+2)$-set the overlapping words must be constant
of the same sign. Neither window can use its valley. If the
first does, the second neither increases nor has its required
valley. If the first increases, the second cannot have that
valley. Hence both increase. The minimum rule gives increasing
gaps on every subtuple. Any forbidden red set has size at
least $r+2$, so \sect{23} excludes it, as it excludes all other
nonblue targets directly.

For blue take a monotone tail. At any first split, three points
in the first child and $r-2$ in the second would give the red
valley. Thus at most two points are lost per step and \sect{23}
gives a contradiction even at singular length.

\subsection{From triples to quadruples}\label{p:25}
At $r=3$ use the lower countercoloring on monotone quadruples
with increasing gaps unless specified otherwise. We may free
a color in any infinite family of colors by shifting along a
sequence of distinct colors with nondecreasing targets. Such
a sequence exists by infinite Ramsey on comparisons, as
cardinals admit no infinite descent.
Explicitly, given this sequence $j_0,j_1,\ldots$, send each
occurrence of $j_i$ to $j_{i+1}$. The new homogeneous sets
still miss their targets and the color $j_0$ is unused.
An improper gap list below is one that fails to be strictly increasing.

\pp{Two infinite targets} Name two such colors 0 and 1.
Use 0 for word 010 and 1 for other nonconstant words.
For improper gap lists use 0 on $a>b<c$ and 1 otherwise.
Both special colors omit an alternating word, so take a
monotone tail. Color 0 excludes three points before the
continuing child and one after the split, giving $a,b>c$.
Color 1 excludes two in each child by the valley rule.
Apply \sect{23}. All other colors directly require increasing gaps.

\pp{One infinite target $\chi$} Call it blue. For regular
$\chi$ give another color red to 010 and blue to other
nonconstant words and improper gaps. A red five-set forces
constant words by overlap. Use regular thinning on blue.
For infinitely many finite targets one can instead free red
and give it 010 and the valley, with blue on other nonconstant
words and other improper gaps. A red five-set is impossible
since consecutive valleys cannot occur. Blue loses at most
one point per split.

Suppose $\chi$ is singular and the palette finite.
If $\lambda>\chi$, end homogeneity on $\chi^+$ yields a
sequence of length $\chi+1$ whose triple colors depend on
the first pair, as in \sect{13} since $\chi$ is strong limit.
Erd\H os--Dushnik--Miller followed by infinite Ramsey on the
merged nonblue colors gives a blue $\chi$-set or a nonblue
set of the required finite size minus one on the pairs.
Append the last point in the latter case.

For $\lambda\le\chi$ divide $\chi$ bits into $\cf\chi$
successive intervals of sizes below $\chi$. Color red on 010
and on monotone quadruples whose first differing interval has
run lengths $(2,2)$ or $(1,1,2)$ of equal values. Use blue
otherwise. We check this rule in \sect{26}.

\subsection{Reduction to the singular pair case}\label{p:26}
A red five-set for the last rule has constant words by overlap.
At its first differing interval no value occurs three times
by the forbidden three-to-one split. Four distinct values
are impossible too. Of the two doubles and a singleton,
one can choose four points with three values and a double
other than last. This too is forbidden.

In a monotone blue sequence of initial type $\chi$, at each
successive interval there are fewer than $\chi$ possible
values by strong limit. At most one occurs twice by the
$(2,2)$ rule. That value must therefore have class of size
$\chi$, necessarily last by convexity. At most one point can
precede it by the $(1,1,2)$ rule. After all intervals the
sequence loses at most $\cf\chi$ points yet all remaining
strings agree. Restricting to $2^\lambda$ finishes $r=3$.

\pp{Pairs, assuming the upper premise} For two infinite-target colors $s,t$ with $s$ unused below,
give $s$ to 01 and $t$ to 10. On monotone triples give $s$
to decreasing gaps, using the lower coloring on increasing
gaps. Both special colors permit monotone thinning.
Color $s$ would require an infinite descending gap sequence.
The other colors require increasing gaps. This also works if
$s$ is used but its target is regular, by regular thinning.
Thus infinitely many infinite targets are covered by freeing one.

There are now finitely many infinite targets. Let $\chi$ be
their maximum, in blue, and $\gamma$ the number of other colors.
If $\lambda<\chi$, use any secondary color on 01 and blue
otherwise. There is no secondary four-set, and a blue
$\lambda^+$-set would give $\lambda^+$ increasing splitting
bits. If $\gamma\ge\chi$, the argument in \sect{24} applies
since a $\gamma^+$-set suffices for all lower targets.

For just one infinite target with $\lambda\ge\chi$, a finite
palette is immediate by Erd\H os--Dushnik--Miller and Ramsey.
For a regular infinite target and an infinite palette free one
color, give it 01, give blue to 10 and decreasing gaps, and
use the shifted coloring on increasing gaps. Again the freed
color has no four-set and blue permits regular thinning.

\subsection{Passing from the cofinality to the target}\label{p:27}
Assume $\chi$ and all other infinite targets are singular
and $\gamma<\chi$. Thus $\chi$ is a strong limit. If
$\lambda>\chi$, choose an end-homogeneous sequence of length
$\chi$ as in \sect{13}. For pairs the history bound at any
length $\alpha<\chi$ follows from $|J|^{|\alpha|}\le\chi$.
If each color occurs on fewer than its target number of
earlier points, the union of the finitely many infinite-target
classes has size $<\chi$, as does the union of all finite-target
classes. This is impossible.

Thus $\lambda=\chi$. Write $\theta=\cf\chi$. We will use
the following fact for at most $\theta$ secondary colors with
targets $\kappa_j\le\theta$. Namely, we have
\[
        \theta\ra(\theta,(\kappa_j)_{j\ne0})^2
          \quad\Longrightarrow\quad
        \chi\ra(\chi,(\kappa_j)_{j\ne0})^2 .                       \tag{12}
\]
Let $\mu_i\ge\theta$ for $i<\theta$ increase cofinally to $\chi$
so fast that $\xi_i=(2^{\mu_i})^+\le\mu_h$ for $h>i$.
Choose disjoint blocks $A_i$ of size $\xi_i$. Assume no
secondary target is met.

For each $i$ fix $a_i\in A_i$ whose vector of colors to
$\bigcup_{h<i}B_h$ is realized by $\xi_i$ points for
\emph{every} history $B_h\subseteq A_h$, $|B_h|=\mu_h$.
Both the number of histories and the number of vectors per
history are at most $2^{\mu_i}$. The union of all smaller
classes therefore misses some point of $A_i$.

With all representatives fixed, choose $B_i$ successively.
In the full class matching $a_i$ on the actual history,
keep $\xi_i$ points with the same vector to all later $a_h$,
possible since $|J|^\theta\le2^{\mu_i}$. Erd\H os--Rado gives
a monochromatic $\mu_i^+$-set, necessarily blue. Keep $\mu_i$
of its points. All edges between $B_i$ and $B_h$ for $i<h$
have one color, since for $x\in B_i$ their color equals that
from $x$ to $a_h$. Apply the index arrow. Use one point per
selected block for a secondary color or the full union for blue.

\pp{The fixed instance} Let $\chi=\aleph_{\omega_2}$ be a strong
limit and assume CH. Lemma 1 gives the left side of (12) for the
countably many targets three. Thus the pair arrow holds. For any
countable coloring of triples on $2^\chi$, restrict to $\chi^+$
points and apply \sect{13} with $\chi$ in place of $D$. On the
resulting $\chi+1$ points color pairs of the first $\chi$ using the
last point. A secondary triangle extends to a four, and a blue
$\chi$-set stays blue on triples. Thus both arrows hold, in
particular under GCH. The extension in \sect{5} preserves CH but
makes $2^{\aleph_2}=\chi^+$, so $\chi$ ceases to be a strong limit.

\subsection{Several infinite targets}\label{p:28}
Any subpalette retaining blue and omitting another infinite
target has its lower arrow. Indeed a lower countercoloring in
that subpalette gives one in the full palette with the omitted
infinite color unused, contradicting the preceding argument
with $t$ blue.
With at least three infinite targets, partition secondary colors
into two parts each containing an infinite target. Merge the
second part into blue. Either a first-part target is met, or
a $\chi$-set remains with just blue and the second part.
Apply the other subpalette relation there. With exactly two
infinite targets merge the second into blue first. Only the
binary case needs proof, since its upper premise holds by
restriction. Here $\lambda=\chi$ is essential.

Write $\sigma$ for the second infinite target. If
$\sigma>\theta$, partition $\chi$ into $\theta$ small blocks
and use blue within blocks and the other color across blocks.
This misses $\chi,\theta^+$. Since $\theta^+$ is regular, the construction
in \sect{26} gives an upper countercoloring missing these same
two infinite targets. It also misses the original targets, since
$\theta^+\le\sigma$. Thus $\sigma<\theta$, as $\sigma$
is singular. We claim
\[
          a^b<\theta\qquad(\aleph_0\le a<\theta,\
                              \aleph_0\le b<\sigma).                \tag{13}
\]
Otherwise compare an enumeration of $\theta$ distinct functions
from $b$ into $a$ with their lex order. There is no increasing
sequence of length $\theta$ or decreasing one of length $b^+$.
For either, take the least ordinal domain length admitting
such a sequence. By regularity some first-difference coordinate
occurs on as many adjacent pairs as the length of the sequence.
At any fixed shorter prefix there are at most $a$ rises there
and only finitely many falls, since values are ordinals.
Thus the shorter prefixes already give the forbidden sequence.
Using the comparison across the blocks, and blue within, misses
$\chi,b^+$. Regular stepping again contradicts the premise.

Now $\theta\ra(\theta,\sigma)^2$. In the absence of a blue
$\theta$-set, at each stage $\alpha<\sigma$ and for every list
of $\alpha$ previously collected vertices, store a maximal blue
clique in their common nonblue neighborhood. By (13) and
regularity, fewer than $\theta$ points are collected even in total.
Choose an outside point. Recursively choose in the clique for
the current list a nonblue neighbor of the outside point, by
maximality. This gives a nonblue $\sigma$-clique. Apply (12).

\subsection{Coherent labels for one singular target}\label{p:29}
Only one singular target $\chi=\lambda$ remains, with
$\gamma$ infinite and all other targets finite. If
$\gamma\ge\theta$, divide $\chi$ bits into $\theta$ intervals
as in \sect{25}. Give 01 a reserved secondary color and 10 blue.
On monotone triples use blue for gaps in the same interval,
otherwise a separate secondary color for each ordered pair
of different intervals. There is no secondary four-set by
overlap. In a blue monotone sequence all pair gaps are in one
interval by the minimum rule on triples. Prefixes through it
have fewer than $\chi$ possibilities, a contradiction.

Assume $\aleph_0\le\gamma<\theta$. If the lower arrow fails,
(12) supplies graphs $G_j$ on $\theta$ with no clique of the
corresponding finite size $m_j=\kappa_j$, whose union has no
independent $\theta$-set. We need countably many copies of
each graph assigned to distinct colors of target at least
$m_j$. For bounded targets let $m$ be the largest occurring
infinitely often. Thin successively to an independent
$\theta$-set for each of the finitely many larger-target graphs
by Erd\H os--Dushnik--Miller and discard them. Each infinite
class of equal targets supplies its copies, the class at $m$
also accommodating the remaining finite classes. For unbounded
targets reserve a countable strictly increasing subsequence.
Infinite unreserved classes supply their copies. All other
demands, including reserved ones, are countable and can be
met successively from the reserve.

\pp{Columns} On nonzero limits $z<\chi^+$ take square clubs
$C_z$ of order type at most $\chi$ with coherence at
accumulation points. Include zero in all clubs, preserving
order type bounds and coherence. Fix $g:\chi\to\theta$ with
each fiber of size $<\chi$. Label $x<z$ by a finite word
$q_z(x)$ on $\theta$. A successor column extends the preceding
one with the empty word at the new point. At a limit enumerate
$C_z$ increasingly as $(b_\xi:\xi<\ot C_z)$ and use
\[
          q_z(x)=\langle g(\xi)\rangle{}^\frown q_{b_{\xi+1}}(x)
                 \quad (b_\xi\le x<b_{\xi+1}).
\]
This terminates by strict ordinal descent.

\subsection{Reading the labels from the right}\label{p:30}
Each fixed word has a uniform fiber bound below $\chi$ over
all columns. The empty word occurs only on a finite successor
tail. For a longer word multiply the bound for its suffix by
the larger of $\aleph_0$ and the size of the $g$-fiber of
its first entry. This bounds the union over all eligible
intervals in a limit column. Successors add no nonempty words.

For each limit $\delta\le z$ there is a fixed finite word $u$
such that
\[
                  q_z(x)=u{}^\frown q_\delta(x)
                        \quad\text{on a tail of }\delta .           \tag{14}
\]
Descend to the predecessor at successors above $\delta$.
When a club accumulates at $\delta$, its intervals below
$\delta$ agree with those of $C_\delta$ by coherence. Otherwise
a tail below $\delta$ lies in a single interval. Record its
entry and descend to its upper endpoint, which is at least
$\delta$. Only finitely many descents are possible.

For $x<y<z<\chi^+$ use the first eligible copy $(j,k)$ in
a fixed well-order, giving blue if none is eligible. Eligibility
means the $k$th entries of $q_z(x),q_z(y)$ counted from the
right both exist and form an edge of $G_j$. Fixing the last
point of a homogeneous $(m_j+1)$-set in this copy would give
an $m_j$-clique by projection, impossible.

Suppose $H$ is blue of order type $\chi$, and let
$\eta=\sup H<\chi^+$. The labels in column $\eta$ on $H$
take at least $\theta$ values. Since $\theta$ is uncountable
regular, $\theta$ distinct words have one common positive
length. Some right-counted position takes $\theta$ distinct
values. Take an increasing sequence of length $\theta$ of
points with distinct such values. Every tail gives an edge of
the union graph in projection. Choose $\omega$ successive
pairs giving edges, with supremum $\delta$ below a later
$z\in H$. Use (14) at $\delta$ for columns $\eta,z$.
Above both cutoffs the two words of each pair in column
$\eta$ differ past the common prefix. The unequal entries
therefore persist in column $z$ at the same distance from the
right. This gives a nonblue triple on $H$. Assuming $2^\chi=\chi^+$,
we have contradicted the upper premise. This proves the reduction
and hence Theorem B.\proofend

\section{Independence and the formal statement}\label{verification}
\subsection{The proof of Theorem C}
Suppose ZFC has a model. By constructibility and downward
L\"owenheim--Skolem there is a countable model $W$ of
$\ZFC+(V=L)$. All the calculations inside $W$ use its own cardinals,
finite sequences and power sets. It satisfies $\AP$ by Theorem B,
and both $\nT$ and $\nP$ by \sect{27}, since GCH holds in $W$. It also satisfies
$2^{\aleph_0}=\aleph_1$ and $2^{\aleph_1}=\aleph_2$.

Apply the set forcing (2) in $W$. The forcing assertion proved
in \S\S\ref{model}--\ref{assembly} gives a model of ZFC satisfying
$\nT$ and $\neg\nP$. Closure preserves the two displayed small
powers. As the targets in (1) are admissible and the upper
targets are the prescribed increments, this model falsifies
$\AP$. Consequently the two models agree on the common theory
in Theorem C and give opposite answers to each of its three
questions. Existence of a model of either extension implies
existence of a model of ZFC by forgetting the additional axiom.
This proves Theorem C.\proofend

The consistency argument does not require a transitive model.
One may use the forcing theorem internally to obtain the relative
consistency assertion. Equivalently, over a countable ground,
enumerate its dense sets externally, choose a generic filter
and interpret names by their equivalence classes in the
extension. This last description works also when membership
in the ground is externally ill-founded.

\subsection{What is formalized}
The Lean proof treats $\AP$ as a single first-order sentence
in the language with one binary membership relation.
Inside a model the arities range over all its natural numbers
subject to the stated lower bound. A proof for each externally fixed arity would leave a gap
for a model with nonstandard natural numbers. In the formalization
the positive theorem is proved with the arity as an internal
variable. The negative instance uses $r=2$.

Let $\varphi$ be the sentence called \mf{E1167\_sentence}.
Its five universally
quantified variables range over sets $R,X,I,T,K$. Here $R$ is a
finite set of size at least two, $X$ an infinite set, $I$ the
color set and $K:I\to T$ a function with $|K(i)|>|R|$ for
every $i\in I$. The formula includes $|I|\ge2$. It uses every
subset of $X$ equinumerous with $R$ as a lower edge. At the
upper arrow it replaces $X$ by its power set, $R$ by
$R\cup\{R\}$ and each target set $k$ by $k\cup\{k\}$.
Foundation gives $k\notin k$, so this last operation has precisely
the effect of cardinal addition of one. Homogeneity refers to
all edges contained in the chosen set.

The formalization checks two separate assertions.
\begin{enumerate}
\item In Mathlib's set universe $\mathsf{ZFSet}$, the interpretation
of $\varphi$ is equivalent to the cardinal statement $\AP$.
The public formulation uses an ordinal for the color index and
cardinals for the targets. The correspondence includes the
successor arity, cardinal addition on the targets and the
interpretation of homogeneous subsets.
\item If ZFC has a model, there is a model satisfying $\varphi$
and one satisfying $\neg\varphi$. The ZFC theory includes the
separation and replacement schemes. Its interpretation uses
the same sentence on both sides of the independence result.
\end{enumerate}

Here consistency means satisfiability. In Lean's ambient foundations,
the standard set model supplies the consistency hypothesis for the
second assertion. Neither the relative argument nor this application
determines the truth value of $\varphi$ in that standard model.

\clearpage
\subsection{Guide to the proof files}
The development uses Chucheng Xiang's library for first-order
set theory, constructibility and forcing \cite{Xiang} and the
partition relation from Formal Conjectures \cite{FC}.
The links in the table refer to the fixed revision
\href{https://github.com/spiderduckpig/erdos-1167-lean/tree/8b48ac697a0c833dfc2208822f7a26a68001286f}{\mf{8b48ac69}}.
The formal development separates the internal model arguments
from the external statements about those models.
\begin{center}
\small
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}p{.37\linewidth}p{.58\linewidth}@{}}
\toprule
Claim or construction & Lean source\\
\midrule
Partition relation and sentence & \leandoc{Statement}, \leandoc{ModelFaithful}\\
Forcing levels and widths & \leandoc{ProductLevels}, \leandoc{ProductWidths}\\
Pair countercoloring & \leandoc{PublicOneGap}, \leandoc{PairPrepGround}\\
Replication of the local data & \leandoc{CopyReplicationM}, \leandoc{ProductReplicate}\\
Representatives and enlargements & \leandoc{PublicRows}, \leandoc{EastonGroupStepsM}\\
Assembly and the compatibility test & \leandoc{BridgeMAssembly}, \leandoc{BridgeMSound}\\
CH and the two fixed arrows & \leandoc{BridgeMLift}, \leandoc{IntegrationFixed}\\
Necessary form of a failure & \leandoc{IntegrationLarge}, \leandoc{IntegrationStatement}\\
Constructible models & \leandoc{PublicConstructible}\\
Common theory and independence & \leandoc{PublicShared}, \leandoc{PublicConclusion}\\
Two models in Lean & \leandoc{PublicAmbient}\\
\bottomrule
\end{tabular}
\end{center}

For the special case in \sect{27}, see
\href{https://github.com/spiderduckpig/erdos-1167-lean/blob/8b48ac697a0c833dfc2208822f7a26a68001286f/Step1167/BridgeMLift.lean#L70-L79}{\mf{chiM\_arrows\_of\_ch}}.
The general reduction in \sect{23} is
\href{https://github.com/spiderduckpig/erdos-1167-lean/blob/8b48ac697a0c833dfc2208822f7a26a68001286f/Step1167/IntegrationStatement.lean#L45-L60}{\mf{obstruction\_of\_failure}}.
The theorem \mf{Ground.simultaneous} in \leandoc{PublicConclusion}
puts the triple relation and the failure of the pair relation in
one extension. In the same file \mf{Ground.common\_independence}
gives the simultaneous strengthening of the independence statements.
The entry point \prooflink{Step1167.lean}{\mf{Step1167.lean}}
places the exact cardinal formulation and the two non-entailments
in one theorem.

For a separate comparison, \prooflink{Challenge.lean}{\mf{Challenge.lean}}
imports only Mathlib and specifies four statements. Its four placeholders
mark the comparison targets. The proofs in
\prooflink{Solution.lean}{\mf{Solution.lean}} do not import that file.
The targets are the public formulation together with independence,
existence of opposite models, relative independence and equiconsistency.
The equality between
the stated theory and the theory used in the construction is
proved by reflexivity in \mf{theory\_eq}. This guards against
switching theories at the comparison step.

\pp{Reproducing the check} Use the revision above with the
toolchain and dependency manifest in its root. The following
commands build the solution, list its axiom dependencies and
replay it in a fresh kernel.
\begin{quote}
\small\ttfamily
lake build Step1167 Solution\\
lake env lean Verify.lean\\
lake env leanchecker --fresh --verbose Solution
\end{quote}
The comparison uses Lean~4.36.0 and permits only
\mf{propext}, \mf{Classical.choice} and \mf{Quot.sound}.
On a Linux system with the
sandbox prerequisites, use \mf{lake build Challenge} and
\mf{lake comparator}. See the \prooflink{README.md}{reproduction instructions},
the \href{https://github.com/spiderduckpig/erdos-1167-lean/actions/runs/53079972318}{preflight run}
and the
\href{https://github.com/PalomarRegistry/PalomarSubmission/actions/runs/53081585726}{Palomar mechanical verification}.
These checks concern the Lean statements and proofs. The informal exposition
and the finite experiments below can be read independently.

\clearpage
\appendix
\section{A finite extremal problem and two checks}\label{checks}
In the triangle condition of \sect{12} the labels need agree
only on the two edges from the first vertex. There is a small
extremal problem that tests this asymmetry.

\stated{Proposition} Color the pairs of a finite linear order red or
blue. Assign each red pair one of $s$ labels, each blue pair
one of $t$ labels, where $s,t\ge1$. Forbid $i<j<k$ with
all three pairs of one color and identical labels on $ij,ik$.
The largest possible order is
\[
                            N=2st+s+t+1 .
\]
Indeed the first vertex partitions the rest by outgoing color
and label. Each red part is a blue clique, of size at most $t+1$
by looking at its own first vertex. Each blue part has size at
most $s+1$. This gives the bound.

Set $r=2s+1$. For $0\le i<j<N$ partition the possible
differences $j-i$ by the following table.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Color & Difference & Parameters & Label\\
\midrule
Red & $1+a+rb$ & $0\le a<s,\quad 0\le b\le t$ & $a$\\
Blue & $1+s+a+rb$ & $0\le a\le s,\quad 0\le b<t$ & $b$\\
\bottomrule
\end{tabular}
\end{center}
The full rows of length $r$ and the last $s$ entries cover
$1,\ldots,N-1$ exactly once. Equal red labels give a difference
between endpoints in $\{r,2r,\ldots,tr\}$, all blue. Equal blue
labels give a difference in $\{1,\ldots,s\}$, all red.\proofend

For $s=t=1$ we get a five-cycle and its complement. For $s=2$, $t=1$
the red differences are $1,2,6,7$. The red triangle $0,1,2$ is allowed
because $01$ and $02$ carry different labels.

\pp{Checking the construction}
The program \mf{anc/endpoints.py} tests every pair $1\le s,t\le32$.
It checks the partition by differences and the colors between
vertices in the same outgoing class. For the 154 cases with
$N\le109$ it also examines every ordered triple $i<j<k$.
Among the 9,429,814 triples, 2,538,566 are monochromatic.
None violates the label condition. Identifying the first two
labels within each color whenever possible produces 268,016
violations.

\pp{Origins of copied assignments}
Expanding one block in \sect{21} can add commitments to a
representative in a later block. We therefore copy the entire
current assignment.

The program \mf{anc/transport.py} uses four blocks with two
representatives in each. For each representative it makes two
successive groups of three copies. On a triple $(x,y,z)$ it
records each of the four possible subtuples of $(x,y)$ together
with a terminal argument. The terminal argument is $z$ if its
block index is less than a specified cutoff, and $*$ otherwise.
The test runs all five possible cutoffs. It gives each new
position a distinct token so that two different origins cannot
agree accidentally. The table counts losses of the prescribed
token under the copying rule and two modifications.

\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Comparison & Tests & Full rule & Omit $y$ & Initial only\\
\midrule
Boundary conditions & 1,440 & 0 & 480 & 0\\
Retained pair positions & 480 & 0 & 0 & 0\\
One early, two late & 4,320 & 0 & 1,440 & 1,440\\
Two early, one late & 17,280 & 0 & 0 & 4,320\\
Three blocks & 138,240 & 0 & 34,560 & 51,840\\
\midrule
Total & 161,760 & 0 & 36,480 & 57,600\\
\bottomrule
\end{tabular}
\end{center}
In the first modification, at a two-point insertion one copies old
terminal decisions to $z$ alone. In the second, group expansion
copies only assignments held before any group was expanded.
Both modifications can lose a decision on a triple with one early
and two late vertices. Only the second fails on two early and one late.
Both checks use only the Python standard library. Run them with
assertions enabled.

\clearpage
\phantomsection
\end{document}